\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,microtype,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Regular hypohamiltonian and hypotraceable graphs of prescribed girth},
 pdfauthor={Mack Grenfell},
 pdfsubject={Preprint dated 22 December 2026. Research directed by Mack Grenfell. Arguments, manuscript and checks by OpenAI Codex. Partial Lean verification only.},
 pdfkeywords={regular graphs, girth, spanning paths, Hamiltonian cycles},
 allcolors=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.5ex plus -.5ex minus -.2ex}{1.35ex plus .2ex}
  {\normalfont\Large\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{\color{charcoal}#1.}\enspace\ignorespaces}
\newcommand{\fig}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent
  \begingroup\small\textbf{Figure \thefigure.} #2\par\endgroup}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\page}[2]{\newpage\section{#1}\label{#2}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23.5}{27}\selectfont\bfseries Regular hypohamiltonian and\\
hypotraceable graphs of prescribed girth\par}
\vspace{9pt}
{\large Mack Grenfell\hfill{\normalsize 22 December 2026}\par}
\endgroup\vspace{13pt}

\noindent\begingroup\small\textbf{Abstract.}
For every $k\ge4$ we construct $k$-regular hypohamiltonian and
hypotraceable graphs at every sufficiently large even order $n$, with
any prescribed girth from $4$ to $\lfloor\log_{k-1}(n/4096)\rfloor$.
The main difficulty at odd girth is to break bipartiteness locally while
retaining the restrictions it imposes on spanning paths. We replace an
adjacent pair of vertices by a graph with two different bipartite
subgraphs. Their colour equations together enforce the required restriction,
even when a terminal has many neighbours in one subgraph.
We also count isomorphism classes for fixed degree.\par\endgroup

\section{Results}
A graph is \emph{hypohamiltonian} if it has no spanning cycle and deleting
any vertex leaves a graph with a spanning cycle. Replacing cycle by path
defines \emph{hypotraceable}. All graphs are finite, simple and undirected.
Girth means the length of a shortest cycle.

\begin{theorem}\label{main}
Let $k\ge4$ and $g\ge4$ be integers. For every even integer $n$ satisfying
\[
                   n\ge 2^{120},\qquad 4096(k-1)^g\le n,
\]
there exist two $k$-regular graphs of order $n$ and girth exactly $g$,
one hypohamiltonian and one hypotraceable. Each has vertex connectivity
$\kappa$ satisfying $3\le\kappa\le4$. For even $g$ the hypotraceable
graph can be chosen bipartite.
\end{theorem}

\noindent In particular, five is attainable in every degree $k\ge4$ once
$n$ meets the two size conditions. Write $A_k(n,g)$ for the
number of isomorphism classes with the specified $k,n,g$ in either class,
or in the bipartite hypotraceable class for even $g$.

\begin{theorem}\label{number}
For fixed $k\ge4$, uniformly in the range of Theorem~\ref{main} as
$n\to\infty$ through even integers,
\[
            \log A_k(n,g)=\frac{k-2}{2}\,n\log n+O_k(n).
\]
The same estimate holds with the connectivity restriction above.
\end{theorem}

\noindent Here $\log$ is natural. The count uses a separate result on cubic
pieces \cite[Corollary~10]{count}. The explicit threshold for existence
uses only the elementary ring construction of \cite[\S\S3--4]{cubic}
for these pieces.

\lead{Why use cubic pieces?}
At degree three the corresponding constructions
\cite[Theorem~1]{cubic}, \cite[Theorem~1]{paths} reach
$\log_2 n-\log_2\log_2 n-24$. Here a cubic ball of radius $g$ has
order $O(2^g)=o(n)$ even at the largest target. This leaves room to
choose the shortest cycle before adding matchings. Near the final
degree, we control the cost of each switch by two balls of radius $g-2$.

\vfill
\noindent\begingroup\small\textbf{Contribution and AI disclosure.}
Mack Grenfell directed the work. OpenAI Codex generated the mathematical
arguments, manuscript, figures and checks. The proofs are written, with
partial Lean verification and finite tests. No human verification, peer
review or priority is claimed.\par\endgroup

\page{The four-terminal block}{block}
The constructions of \cite[Theorems~1--2]{regular} give connectivity four
at much smaller orders without prescribing girth. We use their incidence
pattern with different interiors. The following path requirements
isolate what we need from each interior.

A \emph{bag} starts as a balanced bipartite graph, with equally many positive
and negative vertices. It has four distinct ports, two of each sign.
Require a spanning path between any opposite-sign ports and, after each
vertex deletion, a spanning path between the two ports of the other sign.
For certain bags we also ask for two disjoint paths covering the bag,
one between the positive ports and one between the negative ports.
Call this last cover the \emph{same-sign pairing}.

\lead{Incidences}
Use seven bags $a,b,c,A,B,C,Z$ and four single vertices called hubs,
positive $p,P$ and negative $q,Q$. An arrow is an undirected edge from
a positive vertex to a negative one. At a bag use its four ports once each.
Take
\[
\begin{array}{llll}
 a\to b\to c\to a, & b\to A, & p\to b,\ p\to c, & a\to q,\ c\to q,\\
 A\to B\to C\to A, & B\to a, & P\to B,\ P\to C, & A\to Q,\ C\to Q,\\
 p\to Z\to q, & P\to Z\to Q .
\end{array}
\]
The resulting block $W$ has ends $(p,Q)$ and $(P,q)$, in positive then
negative order. Allow extra edges of the indicated signs between the hubs
and $Z$, and extra edges between opposite signs within bags. Retain every
original edge.

\begin{lemma}\label{wing}
The block admits a spanning path between any two hubs of opposite
signs. After any deletion it admits one between the two hubs of the other
sign. Two disjoint paths covering $W$ with all four hubs as endpoints
exist and must give the pairing $pQ\mid Pq$.
\end{lemma}
\begin{proof}
Here are the routes of \cite[Lemma~3]{regular} with $q,Q$ for $y_0,y_1$,
and two further routes. A bag letter stands for a path between its
incident ports in the word.
\begin{center}\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Loss & Visits & Loss or request & Visits\\
\midrule
None & $pZQACPBabcq$ & $+$ in $b$ & $QZPCABabpcq$\\
$p$ & $QZPCABabcq$ & $+$ in $c$ & $QACPBabcpZq$\\
$+$ in $Z$ & $QACBPZpbcaq$ & Same end & $pZqcbaBPCAQ$\\
$+$ in $a$ & $QACPBacbpZq$ & Two paths & $pcabABCQ\mid PZq$\\
\bottomrule
\end{tabular}
\end{center}
Exchange upper and lower case except at $Z$ for the other index. For a negative loss
exchange $p,q$ and $a,b$ in both cases and reverse all arrows. Each intact
bag has one arrival and one departure in the arrow directions. At a positive
loss both arrows enter, and at a negative loss both leave.

In a two-path cover with four hub ends, selected edges at each bag balance
by summing degrees over its two sides. Each triangle of bags needs a hub
edge. Otherwise, for $a,b,c$ say, both bridges to the other triangle are
forced by balance and the need for an exit. Then $B\to a$ forces $a\to b$
and excludes $c\to a$, while $b\to A$ excludes $b\to c$. This isolates $c$.
Thus at most one of $p,q$ and at most one of $P,Q$ can serve $Z$.
It needs two edges of opposite signs. These join one end of $W$ through
$Z$, forcing the other pair too.
\end{proof}

\page{Assembling the two graphs}{outer}
Give a single bag $J$ two ends, each with one port of each sign.
A \emph{link} matches the two terminals of one end to those of
the next. We allow one exceptional $J$, with external signs only.
It joins every opposite-sign pair by a spanning path.
After a deletion it supplies a spanning path between the two ports of
\emph{some} one sign. We also require that no intact
spanning path joins ports of the same sign.
With all four ports used once, sign balance is automatic.

\lead{Cycles}
Use the cyclic order $W_0,J_0,W_1,J_1$ and join facing ends.
Match equal signs except on the return to $W_0$, where signs are reversed
\cite[\S4]{regular}. Suppose there is a spanning cycle. At each member
its selected external incidences are balanced. For ordinary members
this follows by subtracting the two sums of selected degrees. For the
exceptional member two incidences give a spanning path, and four use
all ports. Write $s_i$ for the signed sums on successive links, read at
departure. Then
\[
 s_0+s_1=s_1+s_2=s_2+s_3=s_0-s_3=0.
\]
All vanish, so a link contributes both edges or neither. A block entered
from one junction returns to that junction, by Lemma~\ref{wing} when both
links occur. The cycle cannot visit both junctions. After a deletion
choose the available same-sign path in the damaged member and use one edge
of each link. The three intact members and the return link give four
sign changes. This closes one spanning cycle.

\lead{Paths}
Use five chains $W,J,W$ with opposite signs matched on both links.
Each chain has two exposed ends $u,v$. Propagating signs gives both opposite-sign spanning
traversals from $u$ to $v$. After a deletion we can choose a same-sign
traversal in the damaged member and extend it in both directions.
Each further link and intact member together preserve sign. Conversely an intact
spanning path between exposed terminals cannot end twice at $u$. Parity and connectedness
would force both edges of the first link. Lemma~\ref{wing} would then
join the two path ends inside the first block, missing $J$. The
same holds at $v$. With ends on different blocks each link contributes
one edge by parity, so signs differ. In a two-path cover with all four
exposed ends each link contributes zero or two edges. Either way each
block pairs its own exposed terminals, by Lemma~\ref{wing} or by
isolation. Both paths would miss $J$.

Use Jooken's construction and deletion orders \cite[Observation~5 and
Theorem~6]{jooken} as in \cite[\S5]{regular}. For indices modulo five use
arrows $u_i\to u_{i+1}$ and $v_i\to v_{i-2}$, joining positive to negative.
A spanning path leaves at least three chains free of its endpoints.
Each uses a positive even number of arrows. Four would give the
excluded two-path cover. Thus it uses two, one incoming and one outgoing,
at different ends. Colour those ends by their choices. An arrow between coloured ends
forces different colours, since both ends agree on its use. Every pair
of these chains is joined at $u$ or at $v$, so their $u$ colours are
pairwise different, impossible.

Put the damaged chain at index zero by rotation. Use one of the following
orders, according to the available signs there.
\[
\begin{array}{c@{\qquad}ccccc}
 - &u_3v_3&v_1u_1&u_2v_2&v_0u_0&u_4v_4\\
 + &u_2v_2&v_4u_4&u_3v_3&v_0u_0&u_1v_1
\end{array}
\]
Successive visits use the indicated arrow edges in either direction.
At each extreme choose the unused end's sign opposite the adjoining
arrow terminal. This gives a spanning path.

\page{A junction for odd girth}{junction}
Use four new vertices $0,1,2,3$, called terminals. Write
\[
             C_0=01\mid23,\qquad D_0=02\mid13,\qquad F_0=03\mid12 .
\]
Add the edges $01,23$. External signs are positive at $0,1$ and negative
at $2,3$. We describe two disjoint subgraphs $X,Y$ attached to these
vertices. Call each a sector. Its own signs in the table refer to
\emph{neighbours inside the sector}.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line join=round,line cap=round]
\foreach \y/\lab/\leftname/\rightname in {1.45/X/S/W,-1.45/Y/W/S}{
  \draw[line width=.55pt,fill=black!3] (.35,\y-.44) rectangle (4.05,\y+.44);
  \draw[line width=.55pt,fill=black!3] (6.55,\y-.44) rectangle (10.25,\y+.44);
  \node at (2.2,\y) {$\leftname_{\lab}$};
  \node at (8.4,\y) {$\rightname_{\lab}$};
  \node[left] at (.14,\y) {$\lab$};
  \foreach \h in {-.14,.14}{\draw (4.05,\y+\h)--(6.55,\y+\h);}
}
\foreach \x/\num/\xs/\ys in {1/0/+/+,3.4/1/-/-,7.2/2/+/-,9.6/3/-/+}{
 \draw (\x,1.01)--(\x,-1.01);
 \node[font=\small] at (\x,1.24) {$\xs$};
 \node[font=\small] at (\x,-1.24) {$\ys$};
}
\foreach \x/\h in {1/1,3.4/1,7.2/-1,9.6/-1}{
 \draw[densely dashed,line width=.7pt] (\x,0)--(\x+.38,\h*1.01);
}
\draw[line width=1.15pt] (1,0)--(3.4,0) (7.2,0)--(9.6,0);
\foreach \x/\num in {1/0,3.4/1,7.2/2,9.6/3}{
 \node[draw,circle,minimum size=5.8mm,inner sep=0pt,fill=white] at (\x,0) {$\num$};
}
\end{tikzpicture}
\end{center}
\fig{diagram}{The two sectors of $H$. Each horizontal pair of thin lines matches
opposite signs. The signs in the boxes mark contacts. A dashed line allows
additional contacts of the same sign as the solid line beside it. Each
numbered vertex also has one edge to the old bag, omitted here.}

\lead{One sector}
Join a bag $S$ with the same-sign pairing to a block $W$ by an
opposite-sign link at $(p,Q)$. The free ends of $S$ and $W$ each have
one vertex of each sign. Attach them to the four terminals as shown.
\begin{center}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Sector & 0 & 1 & 2 & 3 & Intact cross pairs & After a loss inside\\
\midrule
$X$ & $S^+$ & $S^-$ & $P$ & $q$ & $03,12$ & $02$ or $13$\\
$Y$ & $P$ & $q$ & $S^-$ & $S^+$ & $02,13$ & $03$ or $12$\\
\bottomrule
\end{tabular}
\end{center}
Here a cross pair joins $\{0,1\}$ to $\{2,3\}$. Allow any number
of additional edges from each terminal at $S$ to distinct vertices of
$S$ of its indicated sign. In particular the block end retains just one
edge at each hub to its respective terminal.

A path spanning the sector can realise either intact cross pair by
using one link edge. Each of $S$, the link and $W$ changes sign.
A deletion in the sector removes one sign change. The surviving
same-sign traversal of the damaged part gives one of the pairs in the
last column. Further, each sector can connect the two terminals at $S$
by a single spanning path. Use the same-sign pairing of $S$ through
both link edges and the $pQ$ path in $W$. Replacing the latter by the
two paths of Lemma~\ref{wing} gives a cover realising $C_0$.

\lead{The restriction at four contacts}
Suppose a system of paths through the sector uses each terminal once
and covers the sector. At $W$ the link is used zero or two times by
parity. With zero, the exposed hubs are paired there. With two, the
same conclusion follows from Lemma~\ref{wing}. Thus the pairing is
$C_0$ even if the two contacts at $S$ are chosen among additional edges.

\page{What the junction can replace}{replacement}
Let $H$ consist of both sectors, the four terminals and the two direct
edges in Figure~\ref{diagram}.

\begin{lemma}\label{junctionlemma}
A spanning path of $H$ between terminals exists exactly for the pairs
of $D_0$ and $F_0$. A two-path cover realises $C_0$. After any vertex
deletion a spanning path realises at least one pair of $C_0$.
\end{lemma}
\begin{proof}
Use the $C_0$ cover of one sector and a single cross pair in the other.
This joins the two paths into one, with ends at the complementary
cross pair. Both choices of sector give all four requests together. For two paths use $01$ through $X$ and $23$ through $Y$.

If terminal $j$ is lost, its mate in $C_0$ joins the other two terminals
using one $F_0$ pair via $X$ and one $D_0$ pair via $Y$. If a vertex of
$X$ is lost, take its available $D_0$ pair and the complementary pair
through $Y$. Add edge $23$ to obtain ends $0,1$. For a loss in $Y$ use
$F_0$ instead.

For exclusion, suppose a spanning path has ends in $C_0$.
For each sector $U$ let $z^U_i$ count its used contacts at terminal $i$.
A count may be two. The two sign vectors of the contacts are
\[
                  \sigma_X=(1,-1,1,-1),\qquad
                  \sigma_Y=(1,-1,-1,1).
\]
Every vertex inside a sector has selected degree two, so bipartite
balance gives $\sigma_U\cdot z^U=0$. The total terminal degrees are
equal within each pair of $C_0$, and the direct edges also contribute
equally within each pair. Hence $z^X+z^Y$ is orthogonal to \emph{both}
vectors. Subtraction shows that each $z^U$ is orthogonal to both. Thus
\[
                     z^U_0=z^U_1,\qquad z^U_2=z^U_3 .
\]
Each sector needs at least two contacts, and the sum of terminal degrees
is six. So a sector carrying a passage across the partition must use
exactly one contact at each terminal. The four-contact restriction of
\sect{junction} then forbids the passage. No direct edge crosses either,
contradicting connectedness.
\end{proof}

\lead{Insertion}
In a junction or middle bag $J$ choose adjacent cubic nonports $x,y$
of signs $+,-$, with four distinct other neighbours, all nonports.
Remove $x,y$. Attach the two old neighbours $a,b$ of $x$ to $0,1$,
and the other neighbours $c,d$ of $y$ to $2,3$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\foreach \offset in {0,6.9}{
 \begin{scope}[xshift=\offset cm]
 \foreach \x/\y/\name in {0/.59/a,0/-.59/b,4.9/.59/c,4.9/-.59/d}{
  \fill (\x,\y) circle (1.7pt);
  \ifdim \x pt=0pt \node[left] at (\x,\y) {$\name$};
  \else \node[right] at (\x,\y) {$\name$};\fi
 }
 \end{scope}
}
\draw (0,.59)--(1.25,0)--(0,-.59) (4.9,.59)--(3.65,0)--(4.9,-.59);
\draw[line width=1pt] (1.25,0)--(3.65,0);
\foreach \x/\name in {1.25/x,3.65/y}{
 \fill (\x,0) circle (2pt);
 \node[above] at (\x,.04) {$\name$};}
\draw[->,line width=.6pt] (5.48,0)--(6.32,0);
\begin{scope}[xshift=6.9cm]
 \draw[fill=black!3] (1.25,-.82) rectangle (3.65,.82);
 \node at (2.45,0) {$H$};
 \draw[line width=1pt] (1.25,.59)--(1.25,-.59) (3.65,.59)--(3.65,-.59);
 \foreach \x/\y/\n/\z in {1.25/.59/0/0,1.25/-.59/1/0,3.65/.59/2/4.9,3.65/-.59/3/4.9}{
  \draw (\z,\y)--(\x,\y);
  \node[draw,fill=white,circle,inner sep=0pt,minimum size=4.6mm] at (\x,\y) {$\n$};}
\end{scope}
\end{tikzpicture}
\end{center}
\fig{insert}{The four neighbours before and after insertion. The heavy edge
$01$ gives the three-edge path from $a$ to $b$ used in \sect{plant}.}

\medskip\noindent An old spanning path, intact
or after a loss outside $H$, lifts through $H$ by a cross path if it used
$xy$, and by the $C_0$ cover otherwise. In particular, losing one
of the four neighbours forces $xy$ on the old path. If a vertex in $H$ is lost and
the surviving pair is $01$, take the old path in $J-y$. Its passage
through $x$ uses $a,b$ and can be replaced by that path in $H$. Use
$J-x$ for $23$.

Conversely an intact spanning path between old ports uses two or four
attachments of $H$. Two induce a spanning path there and hence one
attachment on each side of the punctured bag. Four also balance.
The punctured bag has equal sides, so cancellation of internal edges
forces opposite signs at the old ends. This proves precisely the
exceptional-bag assertions of \sect{outer}, also after any further
bipartite additions inside the punctured bag.

\page{Sparse bags at the required order}{size}
We now choose the bags for Theorem~\ref{main}. Use the ring lemma
\cite[Lemma~4]{cubic} and the safe matching construction in
\cite[\S4]{cubic}. Here is the precise consequence we need.

\begin{lemma}\label{rings}
Let $h\ge 8$, $m\ge1024\cdot 2^h$ and $t\ge3(1+\lceil60\log m\rceil)+3$
be integers. There is a bag on $2mt-2$ vertices with the same-sign
pairing. Its ports have degree two, all other degrees are three, its
girth is at least $h$ and distinct ports have distance at least $h-3$.
\end{lemma}
\begin{proof}
Use $t$ cycles of length $2m$ with alternating signs. Match the positive
vertices in each layer to the negative vertices in the next, cyclically.
Apply the cited safe completion at threshold $h$, starting with no
prescribed pairs. The first link can be completed without prescriptions
by the same switch, which permits up to two. The remaining layers
accommodate two consecutive universal strips, each needing
$1+\lceil60\log m\rceil$ layers. Universality means
that for one, two or three distinct ordered inputs, paths covering the
strip can reach any distinct ordered outputs with the prescribed
correspondence. Extra layers preserve this property by applying fixed
bijective cut rules. Each new link is chosen subject to the graph so
far, including the closing link. There is no initial short cycle,
and none is created.

Remove the adjacent same-index pair of the root layer. The ring lemma
gives a flexible piece in the sense of \cite[\S1]{cubic}. This includes
the paths of \sect{block} and the pairing of ports of like sign.
The four remaining neighbours are distinct and give the stated degrees.
A path between two of them closes through the removed vertices in
two or three more edges.
\end{proof}

\lead{The order equation}
Set $h=g+5$ to leave room both for the lost roots and for the
slightly weaker port distances used in \sect{counting}. Use the insertion only for odd $g$, once in a $J$.
Let $r$ count all bags including the one before puncture, and let $u$
be the net contribution of other vertices. Each sector adds eight bags
and four hubs. The four terminals replace two vertices. Thus
\[
\begin{array}{lcc}
\toprule
 (r,u)&\text{Cycle construction}&\text{Path construction}\\
\midrule
 g\text{ even}&(16,8)&(75,40)\\
 g\text{ odd}&(32,18)&(91,50)\\
\bottomrule
\end{array}
\qquad n=u+2\sum_{j=1}^r(m_jt_j-1).
\]
Put $L=\log_2 n$, $T=200\lceil L\rceil$, $M=\lceil n/(8rT)\rceil$.
Use lengths $T$ except for one $T+1$, initially all of width $M$.
Since $3^g\le n$, we have $2^g\le n^{0.64}$. For $L\ge120$,
\[
             8\cdot100\cdot202L\cdot 2^{15} \le 2^{0.36L}.
\]
This holds at $120$ and $2^{0.36L}/L$ increases thereafter. Consequently $T\le202L$ gives
\[
        M\ge\frac{n}{8rT}\ge 2^{15}n^{0.64}\ge1024\cdot2^h .
\]

The remainder $R=(n-u)/2+r-M(rT+1)$ satisfies $R\ge n/4\ge T^2$.
Indeed $rT+1\le n/32$ and $4T^2\le n$ by the same monotonicity
test for $2^L/L$ and $2^L/L^2$, and
$M(rT+1)\le n(1+1/(rT))/8+rT+1$.
Take $b=R\bmod T$ and $a=\lfloor R/T\rfloor-b$. Increase one width
at length $T$ by $a\ge0$ and the width at $T+1$ by $b$. This uses
$R=aT+b(T+1)$ exactly. Each width is at most $n$, so the required
length is at most $180L+9\le T$. Every bag side, even after puncturing,
has size $s\ge MT-2\ge n/1000$.

\page{Prescribing the shortest cycle}{plant}
Use only the original joins of Sections~\ref{block}--\ref{replacement},
leaving aside the additional contacts and internal matchings. Each hub
and each numbered terminal then has degree four. The vertices in bags
have total degree three. Use one junction or middle bag $J$ for the
following construction. Distances in this section are measured inside
the original sparse bags, or in $J-\{x,y\}$ once the two vertices
have been removed.

\lead{Separation}
For odd $g$ choose the edge $xy$ of \sect{replacement} with both endpoints
at distance at least $g+2$ from all four ports. Avoid the balls of
radius $g+2$ about the ports and take a neighbour, naming the positive
endpoint $x$. Girth at least $g+5$ makes the four other neighbours
distinct. Their mutual distances after removal are at least $g+2$,
by closing paths through the removed pair. Their distances from the
old ports are at least $g+1$.

Call the four ports, and in the odd case these four neighbours,
the contacts of $J$. A remote edge will mean an old edge both of whose
ends are at distance at least $g$ from all contacts and from all
previously specified edge endpoints. Choose one vertex outside the
radius-$g$ balls of the forbidden vertices and take a neighbour.
Minimum degree is at least two, even after puncturing. In a subcubic
graph a radius-$d$ ball has fewer than $3\cdot 2^d$ vertices. The two
choices above exclude at most
\[
        3\max\{16,g+10\}\,2^g < n/500
\]
vertices at any step below. Indeed $g\le L$ and the estimate in
\sect{size} applies. The bag has at least $n/500$ vertices.

\lead{Even girth}
Choose $g/2$ remote edges with a common orientation from negative to
positive. Join the head of each to the tail of the next, cyclically.
The added edges are a matching and the cycle has length $g$, including
when $g=4$.

\lead{Odd girth}
Use the insertion at $xy$. Let $t=(g-3)/2$. Start with an old edge
$bz$ of the punctured bag and choose $t-1$ remote edges, avoiding also
$z$. Orient them all from negative to positive as for $bz$. Add an edge
from each head to the next tail and from the last head to $a$. These
$t$ edges are a matching. The path from $b$ to $a$ has length $2t$.
The return $a,0,1,b$ gives length $2t+3=g$. At five the sole addition
is $za$. Reserve every added edge in either construction.

\lead{Lower bound}
In each old bag mark every vertex incident with an external edge and
also the endpoints of the specified old edges. In the punctured bag
$z$ is at distance at least $g$ from every contact except $b$.
Thus distinct marks at distance below $g$ occur only as endpoints of a
specified old edge. A path shorter than $g$ between such ends is that
edge itself, since any alternative gives an old cycle of length at
most $g$.

A shorter cycle cannot lie in an old bag before the additions.
Each nontrivial stretch of old bag edges on it must therefore be a
specified edge. Retain just those edges, the reserved matching and
all edges outside bag interiors. The edges between hubs form a matching. Each old port
has only one external edge and no retained internal edge. Each numbered terminal meets just one hub,
in a fresh block, and one port of an $S$ bag. What remains has just
the displayed cycle, with trees attached, and forest components.
This proves exact girth before completing degrees.

\page{Completing the degrees}{degree}
From now on measure distances in the \emph{whole current graph}. While
the maximum degree is at most $k$, a radius-$(g-2)$ ball has size less than
\[
 B=2(k-1)^{g-2}\le n/18432,
\]
since the geometric sum is $1+k((k-1)^{g-2}-1)/(k-2)<B$. For every
bag side of size $s$ we have
\[
                       s>4B+g+2k .
\]
Indeed $s\ge n/1000$, $g\le L$ and $k\le1+n^{1/4}$ give the claim,
using $g+2k\le n/10000$ from $L=120$ onwards.

\lead{A switch}
Take two distinct vertices $a,b$ needing one more edge each.
Suppose $cd$ is a removable edge with both ends outside both balls
about $a,b$. Replace $cd$ by $ad,cb$. No new edge duplicates an old
one. A cycle using just one new edge needs an old path of length at
least $g-1$. With both edges the two old paths either join $a$ to $c$
and $b$ to $d$, crossing the distance gap, or join $a$ to $b$ and $c$
to $d$. The latter $c,d$ path avoids $cd$ and so has length at least
$g-1$ by the current girth. Thus every step preserves the lower bound.

\lead{Perfect matchings}
In each bag, using its punctured part when applicable, add $k-3$
successive perfect matchings across the two sides. The reserved edges
count towards the first. For a free left vertex $a$ add any free right
partner outside its ball if possible. Otherwise at most $B$ free right
vertices remain. Take one, $b$. More than $2B$ edges of this matching
are already in place and unreserved, since at most $g$ are reserved.
At most $2B$ edges meet the two balls. Apply the switch with $c$ on
the left. The matching grows by one. No earlier matching or original
edge is removed.

\lead{The last deficits}
All bag vertices now have degree $k$. At each $W$ use the last matching
in $Z$ to perform $k-4$ switches for each of the pairs $(p,q),(P,Q)$.
Give the positive hub the negative endpoint and conversely. For each
sector use the last matching in its $S$ to perform $k-4$ switches for
the two numbered terminals attached there. Give each the endpoint
of its indicated sign in the table of \sect{junction}. Each numbered
terminal belongs to exactly one such pair. There are fewer than $2k$
spent edges per matching and at most $2B$ too close at each step.
Only unspent matching edges are used. No reserved edge lies in $Z$ or
$S$.

The resulting graphs are simple and $k$-regular. The specified cycle
and all original routes survive. The added contacts are precisely of
the allowed kinds. The exclusions in Sections~\ref{block}--\ref{replacement}
therefore still hold. At even girth the entire path construction respects
one bipartition, since all its links and outer arrows join opposite signs.

\lead{Connectivity}
A hypohamiltonian graph remains connected after two deletions by opening
a surviving spanning cycle. In the path construction the graph on the
five chains is $K_5$. Losses in different chains leave each connected
and cost at most two joins. With both losses in one chain, cut its
one-deletion spanning path at the second loss. Each remaining component
contains a surviving exposed terminal and hence attaches to the intact
chains. Finally the four external neighbours of an unmodified $J$
separate it in either graph. This proves Theorem~\ref{main}.\hfill$\square$

\page{Counting isomorphism classes}{counting}
\begin{proof}[Proof of Theorem~\ref{number}]
Fix $k$ and use the bag orders of \sect{size}. For the initial bags use
\cite[Corollary~10]{count} with its girth parameter $h=g+5$ and
$\alpha=1$. For order $v=2mt-2$ this requires
$v\ge 2^{2\lceil h/2\rceil}$ and $v$ sufficiently large, uniformly in $h$.
Here $v\ge n/500$ and $2^{2\lceil h/2\rceil}\le64n^{0.64}$.
The corollary supplies flexible pieces of girth at least $h$ and port
distances at least $h-4=g+1$. This last bound suffices everywhere in
\sect{plant}. There are at least $\exp((v/2)\log v-O(v))$ choices up
to isomorphism. Choose fixed representatives and ports, and fix all
choices through \sect{plant} for each tuple. The logarithm of the
number of tuples is at least
\[
              \sum_v (v/2)\log v-O(n)=(n/2)\log n-O(n),
\]
where the sum is over slots with multiplicity, since their number is
bounded and their orders sum to $n-u$.

\lead{Counting a matching}
Adapt the tagged switch of \cite[Lemma~6]{count} using the full balls
of \sect{degree}. Set aside reserved pairs in the first round, leaving
$q$ free positions on each side. Fix an order of the left positions.
After matching the first $i$, let $a$ be next. Tag one of the $q-i$
free right positions $b$. Index $q$ disjoint sets by right positions
$d$, taking the singleton $\{d\}$ when free and the pair $\{c,d\}$
when matched to $c$. At least $q-2B$ sets avoid both balls about $a,b$.
For a singleton add $ad$, forgetting the tag. For a pair perform the
switch of \sect{degree}.

Given the new partial matching, $d$ is the partner of $a$. A direct
preimage is obtained by removing $ad$ and guessing one of $q-i$ tags.
For a switch, guess $c$ among the $i$ earlier left positions. Its partner
gives $b$, determining the preimage. Consequently the number of partial
matchings grows by a factor at least $(q-i)(q-2B)/q$. This gives at least
\[
                       q!(1-2B/q)^q
\]
completions of this round. We count distinct resulting matchings,
forgetting their histories. Here $q\ge s-g>4B$ and $q$ is comparable
to $n$. For each of the $k-3$ rounds the sum of $q$ over bags is
$n/2-O(g+1)$. Thus the rounds add at least
$(k-3)(n/2)\log n-O_k(n)$ to the logarithm, by $\log(q!)=q\log q-O(q)$ and
$g\log n=O((\log n)^2)$. Complete the final hub
and terminal deficits deterministically.

\lead{Forgetting the construction}
On one representative of an output mark its boundedly many hubs,
terminals and ports, the bag of each remaining vertex, and every
internal edge by its round or as original.
Record also the $O_k(1)$ final switches with their partners, the
$O(g)$ reserved edges and the four neighbours of the puncture when used.
This costs $\exp(O_k(n))$ choices, since $g=O(\log n)$. Undo the switches,
strip off all added matchings and restore the missing pair to recover
the original bags. Each is connected. An isomorphism to its fixed
representative is specified by the image of one vertex and the orders
of neighbours along an exploration, at most $v(k!)^v$ possibilities.
Thus the same cost recovers the matchings on the fixed representatives.
This proves the lower bound after forgetting labels.

For the upper bound pair $kn$ labelled incidences in at most
$(kn)^{kn/2}$ ways. All graphs counted are connected, since every vertex deletion leaves
a connected graph and $n\ge3$. Each class has at least
$n!/(n(k!)^n)$ labellings by the same exploration bound. Taking
logarithms gives the other inequality.
\end{proof}

\page{Scope of the results and checks}{checks}
\lead{Connectivity and earlier constructions}
The dense bags of \cite[\S6]{regular} have specific properties after
two or three vertex deletions. The sparse routing lemma alone does
not give those properties. Our proof gives $3\le\kappa\le4$.
At girth four one can separately obtain equality $\kappa=4$
from \cite[Theorems~1--2]{regular}. Indeed the orders here exceed
$150k+40$. In an ordinary size-$2k$ bag the two nonports of each
sign needed for a square exist since $k\ge4$, and the only missing
edges of the complete bipartite bag meet ports. Each member is
bipartite and the edges between members form a matching, so there is
no triangle.

The two wings and middle in \cite[Lemma~6]{paths} also restrict the
ends of spanning paths. That paper uses diagonal terminal pairs and
Thomassen's circular join \cite[Theorem~3]{paths}. We use the five
chains of \cite[\S5]{regular} throughout. The exact vertex and cyclic
edge connectivities of the cubic outputs in \cite{paths} do not
transfer by increasing degrees.

\lead{A finite check at the smallest odd girth}
The accompanying files use the order-$124$ piece of the finite
supplement to \cite{cubic}, obtained from the Tutte $12$-cage by
deleting an adjacent pair. Seventeen copies give a modified $J$ on
$17\cdot124+10=2118$ vertices. The test checks the seed paths,
makes both matching rounds for degree five, and checks the resulting
degrees, a pentagon and the absence of triangles and squares.
Every nonport has degree five and the four old ports have degree four.
It checks four intact spanning paths and one for every deletion against
the resulting edge set. This example tests the modified bag alone.

\lead{Formal scope}
Lean 4.24.0 proves the incidence contradiction of Lemma~\ref{junctionlemma},
allowing repeated contacts, and checks explicit positive terminal
orders from the sector routes. It also checks the transfer of balance
at the puncture, the signed ring equations, the final colour contradiction
and two switch inequalities. The translation from graphs, sector and
bag constructions, path lifting, connectivity and counting arguments
remain written mathematics. No computation is required for either theorem.

\lead{Attribution}
The block and the two outer constructions follow \cite{regular}.
That paper credits an earlier four-terminal reduction by Claude Fable~5.2.
Jooken's two deletion orders are used in \sect{outer}.
The adjacent-pair insertion adapts the routing method of
\cite[\S2]{cubic}. The present sectors separate the contacts that
may be repeated from the hubs that enforce the pairing.

\end{document}